\documentclass[11pt,letterpaper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amsthm,amssymb,mathtools}
\usepackage[margin=1.17in,headheight=14pt]{geometry}
\usepackage{microtype,enumitem,xcolor}
\definecolor{ink}{RGB}{15,53,95}
\usepackage[colorlinks=true,linkcolor=ink,citecolor=ink,urlcolor=ink]{hyperref}
\hypersetup{pdftitle={Graph Homomorphism Inequalities via Entropy and Transport},pdfauthor={Contributed by Ruonan Li and Chuandong Xu}}
\newtheorem{theorem}{Theorem}

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\numberwithin{equation}{section}

\newcommand{\E}{\mathbb E}
\newcommand{\one}{\mathbf 1}
\newcommand{\eps}{\varepsilon}

\DeclareMathOperator{\supp}{supp}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\setlist{leftmargin=*,itemsep=.25em,topsep=.4em}
\title{\bfseries\LARGE Graph Homomorphism Inequalities\\via Entropy and Transport}
\author{\normalsize Contributed by Ruonan Li and Chuandong Xu\thanks{The mathematical results and proofs were obtained by AI agents. See the statement on contributions and AI use at the end of this paper.}}
\date{}

\newcommand{\kl}[2]{D(#1\Vert #2)}

\begin{document}
\maketitle
\begin{abstract}
Given two finite simple graphs $F,G$, each with at least one edge
and no isolated vertices, and a real number
$c>0$, we characterize when $t(F,W)\ge t(G,W)^c$ for every graphon
$W$. One criterion compares maximum extension entropies separately
for each finite input law. A second gives a single probability
distribution on homomorphisms $F\to G$ that transports every compatible
system of edge marginals within a relative entropy budget.
The same distribution compares freely chosen vertex and edge potentials
on the source with the weighted products they induce on the target,
with an exact decomposition of the gap for positive finite data.
For a fixed homomorphism $F\to G$, the full vector of subset entropies
determines the maximum extension entropy for every input law if and
only if $F$ is a forest. In a transport from a graph to itself at
cost one, every supported map preserves vertex and edge orbits.
For a connected graph, such a transport can assign positive mass
to a map onto one edge if and only if the graph is weakly norming.
\end{abstract}

\section{Introduction}

Write $v(H)$ and $e(H)$ for the numbers of vertices and edges of a
finite simple graph $H$. Its homomorphism density in a graphon, that
is, a symmetric measurable function $W\colon[0,1]^2\to[0,1]$, is
\[
 t(H,W)=\int_{[0,1]^{V(H)}}\prod_{xy\in E(H)}W(z_x,z_y)\,dz.
\]
For a finite simple host $K$ on $n\ge1$ vertices we write
$t(H,K)=|\Hom(H,K)|/n^{v(H)}$. We study the comparison
\begin{equation}\label{eq:comparison}
 t(F,W)\ \ge\ t(G,W)^c \qquad\text{for every graphon }W .
\end{equation}
Throughout, $c>0$ is real and $F,G$ have at least one edge and no
isolated vertices. Put $f=v(F)$ and $g=v(G)$. Deleting isolated
vertices does not change a density. The least admissible $c$, when
finite, is the homomorphism density domination exponent, denoted by
$\rho(G,F)$ in \cite[Definition~1.3]{Stoner} and by $C(F,G)$ in
\cite[Definition~2.1]{BRRW}. Taking $G$ to be a single edge and $c=e(F)$ gives the
inequality in Sidorenko's conjecture for bipartite $F$ \cite{Sid}.

An entropy proof of such a comparison often starts with a uniformly
random homomorphism of $G$ into a host $K$. One tries to use it to
construct a random homomorphism of $F$ into $K$ of sufficiently large
entropy. Which information about the first homomorphism should one
preserve? Preserving the law of the whole map under a substitution of
variables can be too expensive: it identifies every two variables
sent to the same vertex. Preserving the joint law at the ends of
each edge suffices to keep every edge legal. The freedom to couple
the remaining variables is essential.

\subsection{A choice for each law}
Let $\Phi=\Hom(F,G)$. For a finite-valued random vector
$X=(X_i:i\in V(G))$ with law $P$, set $h(P)=\max_i H(X_i)$.
Except where specified, entropies use natural logarithms.
For $\phi\in\Phi$, let $M_\phi(P)$ be the maximum of $H(Y)$ over
vectors indexed by $V(F)$ with
\begin{equation}\label{eq:pull}
 (Y_x,Y_y)\ \overset{\mathrm d}=\ (X_{\phi(x)},X_{\phi(y)})
 \qquad(xy\in E(F)).
\end{equation}
The copy $Y_x=X_{\phi(x)}$ proves feasibility. The maximum exists
by compactness. Even if $\phi(x)=\phi(x')$, the optimization uses
distinct positions $x,x'$.

\begin{theorem}[Pointwise criterion]\label{thm:point}
Comparison \eqref{eq:comparison} holds if and only if
$f\le cg$ and for every finite joint law $P$ with
rational masses,
\begin{equation}\label{eq:point}
 \max_{\phi\in\Phi} M_\phi(P)-f h(P)
 \ \ge\ c\bigl(H(P)-g h(P)\bigr).
\end{equation}
An empty maximum is $-\infty$.
\end{theorem}

The subtraction involving $h(P)$ accounts for the order of the host.
It cannot in general be omitted when comparing densities rather than
counts. For instance, take $F=G$, $c>1$ and independent fair bits
at the vertices. The comparison holds, but dropping the two terms
in $h(P)$ would require $H(P)\ge cH(P)$. When the comparison fails,
there is a finite counterexample with no more edge orbits than $G$
and at most one more vertex orbit (Corollary~\ref{cor:orbit}).

\subsection{One distribution for all inputs}
For each $i\in V(G)$ choose a finite nonempty set $\Omega_i$ with a
strictly positive reference probability $\mu_i$. A table
$\beta=(\beta_{ij}:ij\in E(G))$ of probability laws on
$\Omega_i\times\Omega_j$ is \emph{compatible} if there is one joint
law having all these marginals. Agreement of the one-coordinate
marginals alone need not suffice. We take $\beta_{ji}$ to be
the transpose of $\beta_{ij}$ and use the same convention for edge
functions. Write
\begin{equation}\label{eq:cost}
 I_G(\beta;\mu)=\min_{Q:\,Q_{ij}=\beta_{ij}}\kl{Q}{\bigotimes_i\mu_i},
 \qquad
 \kl{Q}{\nu}=\sum_{z:Q(z)>0}Q(z)\log\frac{Q(z)}{\nu(z)} .
\end{equation}
For $I_F(\phi^*\beta;\phi^*\mu)$ we use a copy of $\Omega_{\phi(x)}$
at each $x$ and impose \eqref{eq:pull} with the given edge laws.
We suppress the reference probabilities where unambiguous.

Given a probability distribution $w$ on $\Phi$, its loads are
\[
 V_i(w)=\E_w|\phi^{-1}(i)|,\qquad
 L_b(w)=\E_w|\{a\in E(F):\phi(a)=b\}|,
\]
where edges are unordered. We call $w$ a \emph{transport} at cost
$c$ if $V_i(w),L_b(w)\le c$ for all $i,b$, and
\begin{equation}\label{eq:info}
 \sum_{\phi\in\Phi} w_\phi I_F(\phi^*\beta;\phi^*\mu)
             \ \le\ c I_G(\beta;\mu)
\end{equation}
for every choice of the finite spaces, positive reference
probabilities and compatible table.

\begin{theorem}[Uniform transport]\label{thm:transport}
Comparison \eqref{eq:comparison} holds if and only if a transport
at cost $c$ exists. The distribution $w$ depends only on $F,G,c$.
\end{theorem}

In particular, if $e(F)=ce(G)$, then all edge loads equal $c$,
since they sum to $e(F)$. The analogous assertion holds for vertex
loads. The load bounds and the infinite family of inequalities
\eqref{eq:info} define a closed convex set of transports in the
finite-dimensional simplex of probability distributions on $\Phi$.

To see the change of quantifiers in a familiar special case, suppose
$f=cg$. Now $V_i(w)=c$ for all $i$. With reference laws the
one-coordinate marginals of $P$ on their supports, the divergence of
$P$ is $\sum_i H(X_i)-H(P)$. The same identity on the source, with
$M_\phi(P)$ in place of $H(P)$, turns \eqref{eq:info} into the bound
\[
                 \sum_\phi w_\phi M_\phi(P)\ \ge\ cH(P).
\]
Indeed, for the edge table $\beta$ of $P$ and $\mu_i=P_i$ we have
$I_G(\beta;\mu)\le\kl{P}{\bigotimes_i P_i}$ by \eqref{eq:cost};
the target law need not itself maximize entropy.
Thus even the average for a single choice of $w$ works in place of
the input-dependent maximum in \eqref{eq:point}.

The key to the uniform assertion is to pass first to partition
functions with one space per vertex of $G$. On these inputs, taking
products adds the vectors of log discrepancies indexed by $\Phi$.
Separation then selects a common distribution. In
Section~\ref{sec:uniform} we show that the resulting partition
function inequality \eqref{eq:colored} is equivalent to the
transport conditions. In Section~\ref{sec:pot} the budget pays
for independent changes of the interaction at \emph{each} occurrence
of an edge, including occurrences in different maps in the support
of $w$. We use the resulting
equality conditions to study self-comparisons in Section~\ref{sec:self}.

\subsection{Relation to earlier work}

Kopparty and Rossman \cite[Lemma~4.2 and Section~5]{KR} use the entropy of a
uniform homomorphism and pullbacks along homomorphisms in studying
domination of \emph{counts}. Their lower bound for a chordal graph
on the left is sharp if the graph on the right is series-parallel
\cite[Theorems~3.1 and~3.3]{KR}. For
densities the direction of optimization in the exponent changes,
and the order of the host enters explicitly. For pairs of forests
and the exponent given by the ratio of the edge counts, Behague,
Crudele, Noel and Simbaqueba \cite[Section~2, Theorem~2.15]{BCNS}
give a self-contained treatment of the corresponding specialization
of the Kopparty--Rossman program, in terms of homomorphisms and
vertex and edge capacities. For general graphs, the additional
constraint \eqref{eq:info} involves the joint law at the ends of
each edge.

The use of prescribed marginals to prove graph inequalities has a
direct antecedent in Szegedy's entropy approach \cite{Sze1,Sze2}.
In particular, \cite[Definition~5.3, Theorem~1 and Corollary~9.1]{Sze2}
discusses maximum entropy extensions, realizes a common bipartite
edge law by type classes on which coordinate permutations act
transitively and gives an entropy
criterion for Sidorenko's property. The permutation symmetry of type
classes also underlies the group approximation of entropy vectors
by Chan and Yeung \cite[Theorem~4.1]{CY}. Our typed hosts have a
separate law for each edge of $G$. Grouping homomorphisms into such
a host by their projections to $G$ gives a sum over $\Hom(F,G)$.

For a Boolean conjunctive query under bag-set semantics, the
number of satisfying assignments is the multiplicity of the empty
output tuple. Abo Khamis, Kolaitis, Ngo and Suciu \cite{Bag}
derive tests for containment under bag-set semantics by taking
maxima over homomorphisms and tree decompositions. Their condition
is sufficient in general and necessary for an acyclic containing
query; see \cite[Section~4]{Bag}. In the setting of linear
information inequalities the same authors \cite[Theorem~16]{Decision}
show that a valid finite maximum can be replaced by a single valid
convex combination. We apply separation to the logarithms of
partition functions before passing to entropy. When $F$ contains
a cycle, even for a fixed $\phi\colon F\to G$ the entropy vector
of $P$ does not determine $M_\phi(P)$ (Theorem~\ref{thm:forest}).

\section{Types and the pointwise criterion}\label{sec:point}

For simultaneous approximation of finitely many homomorphism densities
we may use finite simple hosts. Indeed, sample $n$ independent uniform
points and put edges between distinct indices independently conditional
on the points, with probabilities given by $W$. For a fixed test $H$,
noninjective assignments contribute $O_H(n^{-1})$ to the normalized
count. Each injective assignment has expected weight $t(H,W)$, and
pairs of assignments with disjoint images are independent. The
variance is $O_H(n^{-1})$.

For a law $Q$ on $d$ letters with denominator dividing $N$, write
$\mathcal T_N(Q)$ for the strings of length $N$ and empirical law
$Q$. We use the bounds
\begin{equation}\label{eq:type}
 (N+1)^{-d}e^{NH(Q)}\le |\mathcal T_N(Q)|\le e^{NH(Q)}.
\end{equation}
Under $Q^{\otimes N}$ each such string has probability $e^{-NH(Q)}$.
The prescribed count vector is a mode of the multinomial law:
moving one count from a letter above its prescribed count to one
below it cannot decrease the mass, by the factorial formula (restrict
to the support of $Q$). There are at most $(N+1)^d$ vectors.
This proves both bounds. Under any positive product sampling law
$\nu^{\otimes N}$ the corresponding probability bounds have
$-\kl{Q}{\nu}$ in place of $H(Q)$.

\begin{proof}[Proof of Theorem~\ref{thm:point}]
Taking $W$ to be the indicator of $[0,s]^2$ for $s\in(0,1)$ gives
$s^f\ge s^{cg}$, since both graphs have no isolated vertices.
Testing on $G$ itself shows that $\Phi\ne\varnothing$.

Fix a rational $P$ and let $N$ range over multiples of its denominator.
Form a graph $Y$ with disjoint classes
$\{i\}\times\mathcal T_N(P_i)$. Join $(i,u)$ to $(j,v)$ if $ij$ is
an edge of $G$ and the empirical law of the pairs $(u_\ell,v_\ell)$
is exactly $P_{ij}$. Thus $\log v(Y)=Nh(P)+O(\log N)$. Each string
of joint letters of type $P$, read by columns, gives a different
homomorphism $G\to Y$. Hence
\[
 \log |\Hom(G,Y)|\ge NH(P)-O(\log N).
\]
Every homomorphism $F\to Y$ induces a map $\phi\in\Phi$ by projection.
For a fixed $\phi$, the array of strings has an empirical joint law
on the $F$-positions satisfying \eqref{eq:pull}. There are polynomially
many such types, each contributing at most $e^{NM_\phi(P)}$ arrays.
Consequently
\[
 \log |\Hom(F,Y)|\le N\max_\phi M_\phi(P)+O(\log N).
\]
Apply \eqref{eq:comparison} to $Y$, divide the logarithms by $N$
and let $N$ tend to infinity.

Conversely, let $K$ have $n$ vertices and suppose
$\Hom(G,K)\ne\varnothing$, the other case being immediate. Use
the uniform law $P$ on this set. Every extension in \eqref{eq:pull}
is supported on $\Hom(F,K)$, by checking the edges separately.
It follows from \eqref{eq:point} that
\[
 \log|\Hom(F,K)|\ge c\log|\Hom(G,K)|+(f-cg)h(P)
 \ge c\log|\Hom(G,K)|+(f-cg)\log n .
\]
The last sign is why the vertex bound is part of the theorem. Divide
out the orders and use finite approximation.
\end{proof}

\begin{corollary}[Finite witnesses]\label{cor:orbit}
If \eqref{eq:comparison} fails, it fails on a finite simple graph
admitting an induced copy of $G$ as a retract, with at most
$o_V(G)+1$ vertex orbits and $o_E(G)$ edge orbits. Here $o_V,o_E$
refer to automorphisms, with edges unoriented.
\end{corollary}

\begin{proof}
Choose a strict counterexample $K$ as in the converse proof. Use its
uniform law $P$ in the construction of $Y$, padding by isolated
vertices to order $g n^N$; call the result $Y_N$. A joint string of
type $P$ selects one vertex of each class. The selected vertices
induce $G$, and projection to the class labels, extended arbitrarily
on the added vertices, gives the retraction.

Write $a=|\Hom(G,K)|$. The joint strings and \eqref{eq:type} give
\[
 t(G,Y_N)\ge g^{-g}(N+1)^{-a}t(G,K)^N.
\]
In the other direction, for \emph{any} simple graph $J$ delete its
isolates to obtain $J^\circ$. A homomorphism from $J^\circ$ uses no
padding. Once the class labels are fixed, each of its $N$ rows is
a homomorphism to $K$, since every prescribed pair is supported
on edges of $K$. Thus
\[
 t(J,Y_N)\le
 \frac{|\Hom(J^\circ,G)|}{g^{v(J^\circ)}}t(J,K)^N\le t(J,K)^N .
\]
Taking $J=F$ preserves the strict failure for large $N$. Finally,
permuting the $N$ positions simultaneously is transitive on each
class and on the edges of each given pair of classes. The uniform
law is invariant under precomposition by $\Aut(G)$, so these
automorphisms permute the classes as well. The padding adds at most
one orbit.
\end{proof}

\section{A distribution independent of the host}\label{sec:uniform}

For probability spaces $(\Omega_i,\mu_i)$ attached to the vertices of
$G$ and a bounded nonnegative measurable function $K_b$ of the two
coordinates on each edge $b$, put
\[
 Z_G(K)=\int\prod_{ij\in E(G)}K_{ij}(z_i,z_j)\,\prod_i d\mu_i(z_i).
\]
In $Z_F(\phi^*K)$ the measures are pulled back as well: each source
vertex is integrated separately. The intermediate assertion in the
proof of Theorem~\ref{thm:transport} is
\begin{equation}\label{eq:colored}
 \sum_\phi w_\phi \log Z_F(\phi^*K)\ \ge\ c\log Z_G(K)
\end{equation}
for all finite spaces with positive reference probabilities and
all $0<K_b\le 1$. We will show that the distributions satisfying
\eqref{eq:colored} are \emph{exactly} the transports. Sums and
products involving logarithms or powers weighted by $w$ may always
be restricted to its support.

\subsection{From an ordinary kernel to a family of tests}

Suppose \eqref{eq:comparison} holds. Choose positive numbers
$a_i$ summing to one. On a probability space partitioned into parts
of masses $a_i$, give part $i$ the conditional law $\mu_i^{\otimes N}$.
Between parts $i$ and $j$ put the product of the $N$ copies of
$K_{ij}$ if $ij\in E(G)$, and put zero elsewhere. This is a single
symmetric step graphon $W_N$: the reverse block is the transpose.
For $J=F,G$ we have exactly
\begin{equation}\label{eq:blocks}
 t(J,W_N)=
 \sum_{\psi\in\Hom(J,G)}\left(\prod_{x\in V(J)}a_{\psi(x)}\right)
                         Z_J(\psi^*K)^N .
\end{equation}
Retain the identity summand for $G$, take $N$th roots, and let $N$
tend to infinity. The vector
\[
 d(K)_\phi=\log Z_F(\phi^*K)-c\log Z_G(K)
\]
has at least one nonnegative coordinate. The index of this coordinate
could so far depend on the entire test.

To combine two tests, take the product of the two spaces at each
vertex and multiply the two functions on each edge. Independence
adds their discrepancy vectors. It follows that the closed convex
cone generated by all the $d(K)$ misses the open negative orthant.
Indeed, a point of intersection would give a finite nonnegative
combination with every coordinate strictly negative. Approximating
its coefficients by rationals and clearing denominators would
produce one test with this property. Separating the two cones gives
a nonzero functional nonnegative on the first and nonpositive on the
second. Its coordinates are nonnegative. Normalizing their sum to one
gives \eqref{eq:colored} simultaneously for all tests.

Conversely, taking every space and every kernel the same gives
\eqref{eq:comparison} for strictly positive step graphons. In
particular one can approximate adjacency matrices by replacing zeros
by $\eps>0$. Finite approximation finishes the converse.

\subsection{Reading the loads and information}

Setting just $K_b$ equal to a constant $s\in(0,1)$ and the other
kernels to one gives $L_b(w)\le c$. For $i\in V(G)$ impose membership
in an event of probability $s$ at the $i$-end of every incident
edge. The target partition function is $s$ and the source one is
$s^{|\phi^{-1}(i)|}$: a repeated indicator at a vertex costs only
once, and every source vertex has a neighbour. These tests are
allowed by taking limits from positive functions. Thus $V_i(w)\le c$.

For a compatible table $\beta$, on the length-$N$ product spaces take
$K^{(N)}_{ij}$ to indicate that the joint empirical law is within
$N^{-1/3}$ of $\beta_{ij}$ in $\ell^1$. The same test on $F$ after
pullback uses exactly its prescribed edge marginals. For either graph
$J$, writing $\gamma$ for the relevant table and $\nu$ for the product
of its vertex reference laws, we claim
\begin{equation}\label{eq:types2}
 -N^{-1}\log Z_J(K^{(N)}_J)\longrightarrow
              \min_{Q:\, Q_e=\gamma_e}\kl{Q}{\nu}=I_J(\gamma).
\end{equation}
Here $K^{(N)}_J$ denotes the indicated family or its pullback.

Indeed the $N$ rows before testing are independent with law $\nu$.
By \eqref{eq:type} the negative normalized log probability differs
from the smallest divergence among accepted types by at most
$d\log(N+1)/N$, for $d$ joint letters. Rounding a minimizing extension
to denominator $N$ costs at most $2d/N$ in $\ell^1$ (round down and
distribute the remainder). Every marginal contracts this error.
Thus accepted types exist for all sufficiently large $N$, and
continuity of the divergence gives the upper limit. Conversely every
limit point of accepted types is feasible, which gives the lower
limit by compactness. This argument allows irrational and zero entries
of the table. Apply \eqref{eq:colored} by positive approximation for
each sufficiently large $N$, then use \eqref{eq:types2}. This proves
\eqref{eq:info}.

\subsection{Returning to partition functions}

For later use, if $\nu$ is positive on a finite set and $A>0$, put
$Z=\E_\nu A$ and $P(z)=\nu(z)A(z)/Z$. Direct substitution gives
\begin{equation}\label{eq:gibbs}
 \log Z=\E_Q\log A-\kl{Q}{\nu}+\kl{Q}{P}
\end{equation}
for every probability law $Q$. When $A$ is a product of local
functions on the vertices and edges of a graph with no isolates,
$\E_Q\log A$ is fixed by the edge marginals. Hence the Gibbs law
$P$ uniquely minimizes divergence to $\nu$ for its own marginals.
For a product reference the same optimization maximizes entropy:
\[
 \kl{Q}{\bigotimes_i\mu_i}=-H(Q)-\sum_i\E_{Q_i}\log\mu_i.
\]

Now suppose $w$ is a transport. Take $P$ to be the target Gibbs
law for $K$, with edge table $\beta$, and put
$\ell_b=\E_{\beta_b}\log K_b\le0$. Then
\[
 \log Z_G(K)=\sum_b\ell_b-I_G(\beta).
\]
For each $\phi$ insert a minimizing extension of $\phi^*\beta$
as $Q$ in \eqref{eq:gibbs} for the source. This gives
\[
 \sum_\phi w_\phi\log Z_F(\phi^*K)
 \ge\sum_b L_b(w)\ell_b-\sum_\phi w_\phi I_F(\phi^*\beta)
 \ge c\log Z_G(K).
\]
This proves \eqref{eq:colored}, completing the proof of
Theorem~\ref{thm:transport}.

\begin{corollary}[Composition]\label{cor:composition}
If $w$ transports $F$ to $G$ at cost $c$ and $u$ transports $G$ to
$J$ at cost $d$, the law of $\psi\circ\phi$ for independent
$\phi\sim w,\psi\sim u$ transports $F$ to $J$ at cost $cd$.
\end{corollary}
\begin{proof}
Apply \eqref{eq:colored} for $w$ to the pullback along $\psi$ of
a test on $J$. Average over $\psi$ and apply it for $u$. Pullback
along the composite still uses one separate coordinate at each
source vertex, as required.
\end{proof}

\section{Independent potentials and replacement}\label{sec:pot}

The kernel in \eqref{eq:colored} depends on the target edge, so
several factors on the left may be identical by construction. The
advantage of the information formulation is that none of these
identifications is needed.

For each $\phi\in\supp w$ assign a bounded nonnegative measurable
potential $h_{\phi,x}$ to each vertex $x$ of $F$ and $A_{\phi,a}$
to each edge $a$. These functions live on the spaces specified by
$\phi$, now arbitrary probability spaces. Write $Z_F(A_\phi,h_\phi)$
for the integral of their product with the same independent sampling
as before. Form target potentials
\begin{equation}\label{eq:means}
 g_i=\prod_{\phi,x:\,\phi x=i}h_{\phi,x}^{w_\phi/c},
 \qquad B_b=\prod_{\phi,a:\,\phi a=b}A_{\phi,a}^{w_\phi/c}.
\end{equation}
Only positive weights occur; the empty product is one. In the second
product order the arguments according to the endpoints of $b$.

\begin{theorem}\label{thm:decorated}
For any transport $w$ at cost $c$,
\begin{equation}\label{eq:decorated}
 \prod_{\phi} Z_F(A_\phi,h_\phi)^{w_\phi}\ \ge\ Z_G(B,g)^c .
\end{equation}
For finite spaces with strictly positive reference laws and strictly
positive potentials, let $P$ be the Gibbs law of $(B,g)$, $\beta$
its edge marginals, and $P_\phi$ the Gibbs law of $(A_\phi,h_\phi)$.
For each $\phi$ let $R_\phi$ minimize the source cost for
$\phi^*\beta$. Then
\begin{align}
 &\sum_\phi w_\phi\log Z_F(A_\phi,h_\phi)-c\log Z_G(B,g)\notag\\
 &\quad=\sum_\phi w_\phi\kl{R_\phi}{P_\phi}
       +\left(cI_G(\beta)-\sum_\phi w_\phi I_F(\phi^*\beta)\right).
 \label{eq:defect}
\end{align}
Both terms on the right are nonnegative.
\end{theorem}

\begin{proof}
First consider the positive finite case. Let $U_\phi$ be the source
product of potentials and $U$ the target product. For a single
source factor, its expected logarithm under $R_\phi$ is exactly the
expectation at its target position under $P$. This holds for vertex
factors as well because the graph has no isolates. Thus
\[
 \sum_\phi w_\phi\E_{R_\phi}\log U_\phi=c\E_P\log U .
\]
Apply \eqref{eq:gibbs} on the source with trial law $R_\phi$, and
on the target with trial law $P$. The energy terms cancel by this
identity. The target divergence is $I_G(\beta)$, proving
\eqref{eq:defect}. No bound of one on the potentials is needed.
Approximation from above gives \eqref{eq:decorated} for finite
nonnegative data, ignoring letters of mass zero.

For general spaces sample $N$ independent letters at each vertex
of $G$, independently between vertices, and use the uniform measure
on the $N$ indices at that vertex. Restrict all potentials to the
samples. Taking the products in \eqref{eq:means} commutes with this
restriction. For a fixed integral, assignments using a sample index
twice at the same target vertex form an $O(1/N)$ fraction. In all
remaining assignments the expectation is the desired integral.
In the second moment the same argument applies to the union of two
copies. Boundedness therefore gives convergence in probability, jointly
for our finite list of integrals, and proves \eqref{eq:decorated}.
We may use measurable representatives throughout: every edge joins
distinct types, and null sets of its product measure are almost surely
missed by all sampled pairs.
\end{proof}

In particular, equality for positive finite data requires both a
tight information budget and the correct marginals in every source
Gibbs law of positive weight.

\subsection{Replacing vertices and edges by graphs}

Put a finite graph $D_i$ at each target vertex $i$. For each edge
$b=ij$ choose a connector, a finite graph with two ordered lists of
distinct ports attached injectively to specified vertices of $D_i$
and $D_j$, respectively. The lists are disjoint; all other vertices
are private to this connector. Different connectors may reuse ports.
Let $G'$ be the assembled graph. For $\phi\in\Phi$ assemble $F'_\phi$
using a fresh copy of $D_{\phi(x)}$ at each $x$ and a fresh copy of
the prescribed connector at each edge. Keep every edge contributed
by a piece, even if two of them acquire the same endpoints. We count
parallel edges by multiplying their factors with multiplicity.

\begin{corollary}\label{cor:replace}
Let $w$ be a transport from $F$ to $G$ at cost $c$ and let $W$
be a graphon. Set $\alpha_i=t(D_i,W)$. If every $\alpha_i>0$, then
\begin{equation}\label{eq:replace}
 \prod_\phi t(F'_\phi,W)^{w_\phi}
 \ \ge\ t(G',W)^c\prod_i \alpha_i^{V_i(w)-c}.
\end{equation}
Without any positivity assumption the inequality holds with the last
product omitted.
\end{corollary}

\begin{proof}
Use as the $i$th space the assignments of points of $[0,1]$ to
$V(D_i)$, with product measure tilted by the product of the $W$-factors
of $D_i$ and normalized by $\alpha_i$. Integrating the private
vertices of a connector gives its conditional weight $K_b$ in
$[0,1]$ as a function of the two assignments. By Fubini,
\[
 t(G',W)=Z_G(K)\prod_i\alpha_i,\qquad
 t(F'_\phi,W)=Z_F(\phi^*K)\prod_x\alpha_{\phi(x)} .
\]
In \eqref{eq:decorated} use the pulled-back connector weights and
unit vertex potentials. We obtain $B_b=K_b^{L_b(w)/c}\ge K_b$,
with $B_b=1$ for an unused edge. Substitution gives
\eqref{eq:replace}. Each correction factor is at least one. If
some $\alpha_i=0$, then $t(G',W)=0$ directly.
\end{proof}

For simple outputs one must choose attachments giving no duplicate
edges. In particular, when the same vertex piece and the same
symmetric connector are used throughout, with attachments invariant
under interchanging the ends, all the $F'_\phi$ are isomorphic.
The corollary then gives an ordinary comparison of two graphs.

\section{What the entropy vector misses}\label{sec:switch}

For a forest we can maximize entropy by rooting each component
and sampling each child conditionally on its parent. A cycle may
impose additional constraints between branches. When do the subset
entropies of $P$ suffice to recover $M_\phi(P)$?

\begin{theorem}\label{thm:forest}
Assume $\Phi\ne\varnothing$. For any $\phi\in\Phi$, the value
$M_\phi(P)$ is determined for all finite laws by
$(H(X_S):S\subseteq V(G))$ if and only if $F$ is a forest.
If $F$ contains a cycle, there are two exchangeable laws $P_+,P_-$
with uniform sixteen-letter coordinates and identical subset entropies
such that
\[
                      M_\phi(P_+)>M_\phi(P_-)
                      \qquad\text{for every }\phi\in\Phi.
\]
The laws are restrictions of two fixed infinite exchangeable sequences.
The same strict separation holds for the maximum over $\Phi$ and
for every fixed probability average over $\Phi$.
\end{theorem}

\begin{proof}
In the forest case the chain rule, using a parent-first order, gives
\[
 M_\phi(P)=\sum_{xy\in E(F)}H(X_{\phi(x)},X_{\phi(y)})
 -\sum_{x\in V(F)}(\deg_F x-1)H(X_{\phi(x)}).
\]
Conditioning only on the parent gives the upper bound and the
sampling rule above attains it, with arbitrary choices off the
support.

For the converse, measure entropy in bits. For $j=0,1,2$ form a law
$B_j$ as follows. Each coordinate reports an independent fair switch
and a $j$-bit string. All switches that are on report the same
uniform string; every switch that is off reports its own private
uniform string. The common string, the private strings and all
switches are independent. On any $k$ coordinates the entropy is
\[
             k+j\bigl(k/2+1-2^{-k}\bigr).
\]
Thus the independent products $P_+=B_0\otimes B_2$ and
$P_-=B_1\otimes B_1$ have the asserted alphabet and entropy
properties. Maximum extension entropy adds for independent products:
projection and subadditivity give one bound and independent optimal
extensions give the other.

Fix $\phi$ and write $n=v(F)$. Let $S$ be the set of source
positions with switch on, and let $\mathcal Q$ consist of all laws
of $S$ for which the two switches on every edge are independent
fair bits. All edges see distinct target indices, even if some
nonadjacent vertices have the same image. In particular there is
no equality constraint between the switches at such vertices.
Write $k(S)$ for the number of components of $F[S]$, including
isolates, with $k(\varnothing)=0$. We claim
\[
 M_\phi(B_j)=jn/2+U(j),\qquad
 U(t)=\max_{q\in\mathcal Q}\{H(q)+t\E_q k(S)\}.
\]
Indeed, conditional on $S$, equality of the strings is forced
along every edge of $F[S]$. There are at most
$2^{j(n-|S|+k(S))}$ choices. Assigning a separate independent
uniform string to each component and to each off position attains
this bound and realizes the required joint law on every edge.
Also $\E_q|S|=n/2$.

Let $u$ be uniform on subsets and $q_1$ maximize at $t=1$.
Evaluating at $q_1$ for $t=2$ gives
\[
 M_\phi(P_+)-M_\phi(P_-)
 =U(0)+U(2)-2U(1)\ge n-H(q_1).
\]
Choose the vertex set $C$ of a shortest cycle. On subsets of $C$ put
$\eta(S)=(-1)^{|C|-|S|}$, and put $\eta(S)=0$ elsewhere. Every edge
misses a vertex of $C$, so its signed marginal vanishes by cancellation
in that coordinate. On subsets of $C$,
\[
 k(S)=|S|-e(F[S])+\one_{\{S=C\}}.
\]
The first two terms have degree at most two in the membership bits,
so $\sum_S\eta(S)k(S)=1$. The entropy derivative at $u$ in this
direction is zero. Thus $u+\eps\eta\in\mathcal Q$ improves the
objective at $t=1$ for small positive $\eps$; $H(q_1)<n$.
This works for every $\phi$ with the same two laws, proving all
the assertions.
\end{proof}

\section{Self-transports}\label{sec:self}

A self-transport on $H$ is a transport from $H$ to itself at cost
one. All its expected loads are one. The equality conditions
in \eqref{eq:defect} give a restriction on each map in its support.

\begin{theorem}\label{thm:rigid}
Let $H$ have an edge and no isolated vertices. Every map $\phi$
in the support of a self-transport on $H$ sends each vertex to
its own automorphism orbit and each edge to its own unoriented
edge orbit.
\end{theorem}
\begin{proof}
Give every vertex the same finite probability space with uniform law
and every edge the same strictly positive symmetric matrix $K$.
Use these potentials on every source, with unit vertex potentials.
Since all edge loads are one, the target potentials are identical
to the source potentials. Equality in \eqref{eq:defect} says that
under the common Gibbs law the ordered marginal at $(x,y)$ equals
that at $(\phi(x),\phi(y))$ for every edge $xy$ and every supported
map. Taking limits gives the same assertion for an adjacency
matrix whenever there exists a homomorphism into that host.

Use the alphabet $V(H)$. For $S\subseteq V(H)$ take $K$ to be the
adjacency matrix of $H[S]$ padded with zeros outside $S$. Since $H$
has no isolates, the resulting counts are those into $H[S]$.
Thus for each ordered edge $(x,y)$ the number of maps into $H[S]$
sending $(x,y)$ to $(x,y)$ equals the number sending
$(\phi(x),\phi(y))$ to $(x,y)$; if there are no maps both numbers
are zero. Sum over $S$ with coefficients $(-1)^{v(H)-|S|}$. This
retains precisely the surjections, which are automorphisms. The
identity contributes on the first side, so there is an automorphism
on the second. Its inverse realizes the prescribed images of both
endpoints. This proves the theorem.
\end{proof}

Recall that $H$ is weakly norming if
$W\mapsto t(H,|W|)^{1/e(H)}$ is a norm on bounded symmetric real
kernels modulo null sets. We use the graph H\"older characterization
of Hatami \cite[Theorem~2.8]{Hatami}; for the symmetric formulation
see \cite[Lemma~3.2(a)]{GHL}. It requires that for every family of
bounded symmetric nonnegative kernels on the unit interval,
\begin{equation}\label{eq:holder}
 \int \prod_{xy\in E(H)} K_{xy}(z_x,z_y)\,dz
 \ \le\ \prod_{b\in E(H)} t(H,K_b)^{1/e(H)} .
\end{equation}
For connected bipartite $H$, weak norming in this sense implies
the corresponding inequality for arbitrary rectangular kernels with
a fixed ordering of the two parts, by Lee and Sidorenko
\cite[Theorem~1.3]{LS} and the rectangular H\"older characterization.
In the monochromatic integral the first part always supplies the
first argument.

\begin{theorem}\label{thm:collapse}
A connected graph $H$ with at least one edge is weakly norming if
and only if some self-transport gives positive probability to a map
whose image is a single edge.
\end{theorem}
\begin{proof}
Suppose the probability is $p>0$. Compose $k$ independent copies
of this transport. By Corollary~\ref{cor:composition} the result is
still a self-transport. Once any factor maps onto an edge, the
composite maps onto an edge: homomorphisms cannot identify adjacent
vertices. Thus the probability is at least $1-(1-p)^k$. A limit
point in the closed set of self-transports is supported entirely on
such maps. Unit edge loads force the image edge to be uniform. For
symmetric kernels the two orientations of a collapse give the same
partition function. Apply \eqref{eq:decorated} to the limiting
transport with unit vertex potentials and $A_{\phi,a}=K_{\phi(a)}$.
Since all edge loads are one, $B_b=K_b$. A collapse onto $b$
has source integral $t(H,K_b)$, so \eqref{eq:decorated} gives
\eqref{eq:holder} directly for bounded measurable kernels.

Conversely a weakly norming graph must be bipartite, by testing
the kernel of a complete bipartite graph for definiteness. Fix
its parts $A,B$. Choose an edge $ij$ uniformly with $i\in A$ and
$j\in B$ and map all of $A$ to $i$ and all of $B$ to $j$. To verify
\eqref{eq:colored}, represent each finite vertex space by a
measure-preserving map from the unit interval and pull every $K_{ij}$
back by the corresponding pair of maps. The mixed rectangular
integral is $Z_H(K)$, since a separate uniform variable is used
at each vertex. The monochromatic integral for $ij$ is precisely
the partition function of that collapse. The rectangular inequality
therefore proves \eqref{eq:colored} for the stated distribution.
\end{proof}

For a characterization of connected weakly norming graphs in terms
of graph folds, see Rozho\v{n} \cite[Theorem~1.1]{Rozhon}.

\section*{Statement on Contributions and AI Use}
\addcontentsline{toc}{section}{Statement on Contributions and AI Use}
We initiated and coordinated the research presented in this paper.
The mathematical discoveries, proofs, manuscript, and Lean formalization
were produced by GPT 6.2 Astra and 6.3 Astra. We do not claim personal
credit for the mathematical discoveries or proofs.

\par\medskip\noindent\textbf{Formal verification.}\enspace
All six theorems and three corollaries have been formally verified in Lean.
The formal proof of Theorem~\ref{thm:collapse} derives the finite rectangular
H\"older inequality directly.

The Lean certificate is available at
\mbox{\urlstyle{same}\url{https://github.com/Yazum/lean-entropy-transport}}.

\bigskip
\noindent\begin{minipage}{\linewidth}
\small\raggedright
Ruonan Li, Northwestern Polytechnical University
(\href{mailto:rnli@nwpu.edu.cn}{\texttt{rnli@nwpu.edu.cn}})\\[2pt]
Chuandong Xu, Xidian University
(\href{mailto:xuchuandong@xidian.edu.cn}{\texttt{xuchuandong@xidian.edu.cn}})
\end{minipage}
\end{document}